\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Auxiliary predicates in Horn proofs}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={How Many Auxiliary Predicates Do Horn Proofs Need?},
  pdfkeywords={Auxiliary predicates, Horn rules, closure operators, matroid extensions, polynomial equations}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Reg}{\mathcal R}
\newcommand{\N}{\mathbb N_0}
\newcommand{\Sat}{\operatorname{sat}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\SatR}{\Sat_{\Pi}}
\newcommand{\cl}{\operatorname{cl}}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cD}{\mathcal C_D}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\allowdisplaybreaks[2]
\begin{document}
\title{How Many Auxiliary Predicates\\[2pt] Do Horn Proofs Need?}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We ask how many auxiliary predicates are needed to recover a
finite closure by definite Horn rules, and when a prescribed
rule system admits polynomial meanings for them. For $n$ visible
labels we determine the worst-case minimum total label count
up to a polynomial factor, uniformly in the number of premises
per rule and the number of rules per head. With binary premises
the exponential rate is $1/3$ for unrestricted alternatives and
$1$ for two alternatives per head. With two alternatives and
unrestricted premises it is $1/2$. For auxiliaries in a matroid
extension we obtain lower bounds from covers of the input sets.
For linear visible tests we give a single finite system that
determines the degree needed to interpret every conservative
system. At positive rank the degree equals the maximum cocircuit
rank over the binary field and, over sufficiently large fields, the
maximum cocircuit size after simplification. For integer forms, joint
budgets on labels, bodies and rules stabilize over suitable finite
extensions simultaneously in all degrees.
\end{abstract}

\noindent\textbf{Keywords.} Horn rules, auxiliary predicates, closure operators, matroid extensions, polynomial equations.

\noindent\textbf{2020 Mathematics Subject Classification.} 06A15, 03B05, 68Q17, 05B35.

\section{An intermediate assertion with two possible roles}\label{sec:intro}

On the plane over an arbitrary field, consider three tests
\[
             X:\ x=0,\qquad Y:\ y=0,\qquad E:\ x=y.
\]
Any two imply the third. No single test implies either of the others.
Three binary rules therefore recover all consequences. Now fix five
rules with one new label $Z$.
\begin{equation}\label{eq:opening}
 X\to Z,\qquad Y\to Z,\qquad Z,E\to X,\qquad
 Z,E\to Y,\qquad X,Y\to E .
\end{equation}
Starting from $X,E$ one needs $Z$ to derive $Y$. Inspection of
the eight visible inputs shows that the new rules recover exactly
the same visible consequences as the three original rules.

What can $Z$ mean? It must hold on both coordinate axes. Any
system of affine linear equations true on both axes holds on the
whole plane. At $(1,1)$ the rules with premises $Z,E$ would then
fail. The single quadratic equation $xy=0$ works. Thus the visible
problem needs no intermediate label, the prescribed derivation
needs one, and the least degree of a polynomial meaning for that
label is two.

This example separates two questions. When the rules can be
redesigned, we minimize the number of new names. When the rules
are fixed, we ask whether each name can denote a predicate in a
specified language. Both questions concern one presentation
working on \emph{all} visible inputs, with the same meanings
throughout.

\subsection{Results and scope}

We count a predicate once, however many ways it can be derived.
Theorem~\ref{thm:count} estimates the worst-case minimum total
number of labels, visible and auxiliary. Three possible leading
terms come from three descriptions of a rule system. Short rules
share conjunctions. Very wide rules can instead share disjunctions
and use many of them in one premise set. Proposition~\ref{prop:zero}
identifies exactly when every closure can dispense with auxiliary
labels altogether.

Theorem~\ref{thm:fan} gives an exact cost for mixed equality
tests. Theorem~\ref{thm:matroid} explains how restrictions on
meanings change the cost. On 160 visible elements of rank 80,
binary rules for uniform matroid closure can use $13\,041$
unrestricted auxiliary predicates. If the predicates must come
from elements of one matroid extension, the same task requires
at least $26\,176\,867$ additional elements.

For prescribed rules, Theorem~\ref{thm:least} constructs the
least bounded-degree interpretation of the auxiliary-headed
rules. Theorem~\ref{thm:universal} reduces the question for
\emph{all} conservative systems to one system built from matroid
hyperplanes. Example~\ref{ex:fano} shows why the field matters.
Section~\ref{sec:transfer} treats joint budgets on labels,
distinct premise sets and rules.

\subsection{Relation to earlier work}

Fischer, Jou and Tsou~\cite[Definition~2.1 and Theorem~2.3]{FJT}
use equality of projected closures on all original inputs. They
show how extra attributes can save exponentially many dependencies.
Extended implication sets represent a closure by adding attributes
and restricting the output to the original set
\cite[Definition~27]{Rudolph}. Related formulations use restricted
equivalence and forgetting in propositional logic~\cite{FKL,Lib}.
Steiner extensions for Horn minimization restrict an auxiliary
appearing in a body to be its sole premise with a visible head
\cite[Section~5]{BDMT}. Our unrestricted model permits arbitrary
reuse, including several auxiliary premises and cyclic rules.

Our worst-case argument follows the counting and synthesis
tradition of Shannon~\cite{Shannon}. Here a head with many alternative
derivations costs a single label. Its list of rules can be
exponentially long. Thus the resource in Theorem~\ref{thm:count}
differs from formula length and ordinary circuit size. Separating
bodies from clauses is standard in Horn minimization~\cite{Key}.
The semantics of monotone circuits with feedback is also well
established~\cite{Cycl}. We specify the cost correspondence below.

\section{Visible recovery and admissible meanings}\label{sec:setup}

Let $E$ be a finite set of visible labels. A closure $c$ on $E$
is an extensive, monotone, idempotent map on $2^E$. A rule system
$\Pi$ uses a finite set $Q$ of auxiliary labels disjoint from $E$.
Each rule $B\to z$ has a body $B\subseteq E\cup Q$ and a single
head $z\in E\cup Q$. The empty body is allowed. Rules form a set.

For $S\subseteq E$, let $\SatR(S)$ be the least superset of $S$
closed under the rules. It is obtained by forward chaining, adding
a head when its entire body is present~\cite{ANR}. No auxiliary
is supplied as an input. We call $\Pi$ \emph{conservative} for $c$ if
\begin{equation}\label{eq:cons}
                    \SatR(S)\cap E=c(S)\qquad(S\subseteq E).
\end{equation}
We bound the number of premises of each rule by $k$ and the number
of rules with each head by $R$. Both parameters belong to
$\{2,3,\ldots\}\cup\{\infty\}$. The bound $R$ applies to visible
and auxiliary heads alike. Put
\[
       A_{k,R}(c)=\min_{\Pi}|Q|,\qquad A_k(c)=A_{k,\infty}(c),
\]
where the minimum is over conservative systems meeting the bounds.
For a circuit interpretation, give each distinct body an AND gate
and each label an OR gate with one input from every body producing
it. A visible gate also has its initial bit. Take the least fixed
point, with an empty AND true and an empty OR false.
$A_{k,R}$ charges only the hidden OR gates. In particular,
neither the number of rule applications nor the number of AND
gates is the objective here.

\subsection{Predicates on objects}

Suppose labels $e\in E$ denote truth sets $X_e$ on an object space
$\Omega$. For $S\subseteq E$ put
\[
    X(S)=\bigcap_{e\in S} X_e,\qquad X(\varnothing)=\Omega,\qquad
    c(S)=\{e\in E:X(S)\subseteq X_e\}.
\]
A \emph{semantic interpretation} assigns each $z\in Q$ an allowed
truth set $X_z$ on the same space. A rule is sound if the intersection
of its premises' truth sets is contained in its head's truth set.
A complete semantic presentation requires both soundness of all
rules and~\eqref{eq:cons}. We refer to the names and rules alone as
a \emph{skeleton}. Feasibility of a skeleton asks for sound meanings.
Conservativity can be checked separately.

\begin{proposition}[Unrestricted meanings]\label{prop:monotone}
Every conservative skeleton for the visible closure has a sound
interpretation by monotone Boolean functions of the visible tests,
without any change in names or rules.
\end{proposition}
\begin{proof}
For $x\in\Omega$ let $P(x)=\{e:x\in X_e\}$. It is closed, since
$x$ witnesses failure of every visible test outside $P(x)$.
Declare $z$ true at $x$ if $z\in\SatR(P(x))$. The definition is
monotone in the input profile. The full set of true labels at $x$
is precisely this saturation, by~\eqref{eq:cons}. It is rule-closed.
\end{proof}

The proposition puts no bound on the length or degree of a
definition. Such restrictions can affect feasibility, as in
\eqref{eq:opening}.

\subsection{Reducing the number of rules at a head}

Suppose $R$ is finite and a head $z$ has $b>R$ incoming rules.
Redirect $R$ of them to a fresh label $h$ and add $h\to z$.
The number of rules at $z$ drops by $R-1$. Repeating this step requires
\begin{equation}\label{eq:tree}
                     \ceil{\frac{b-R}{R-1}}\le\frac{2b}{R}
\end{equation}
new labels. The bound follows from
$\ceil{(b-R)/(R-1)}\le(b-1)/(R-1)$.
Old derivations can be replayed, and contracting the new steps
recovers the old deductions. This remains true with feedback.
For soundness one may give each new label the same meaning as $z$
when that predicate is admissible.

In particular $A_{k,R}$ is finite. Take every valid visible
implication, build its body by a binary chain of conjunctions,
and reduce the number of rules per head as just described.
This construction also works in a semantic language containing
all visible conjunctions and copies of visible tests.

\section{The worst case with two rule bounds}\label{sec:count}

All logarithms are to base two. Write $W(n,k,R)=\max_c A_{k,R}(c)$
over closures on the labelled set $[n]$. We add $n$ in the
logarithm to cover regimes where no new labels are needed.

\begin{theorem}[Uniform estimate]\label{thm:count}
For $n\ge1$ put
\begin{equation}\label{eq:rate}
 L=\max\left\{0,\ \frac{n}{k+1},\
             n-\log k-\log R,\ \frac{n-\log R}{2}\right\},
\end{equation}
with $n/(\infty+1)=0$ and $\log\infty=+\infty$. Then
\[
               \log(n+W(n,k,R))=L+O(\log(n+1)).
\]
More explicitly, for an absolute constant $C$ and all sufficiently
large $n$,
\begin{equation}\label{eq:window}
        2^L/n^2 < n+W(n,k,R)\le Cn2^L.
\end{equation}
A fraction tending to one of all labelled closures satisfies
\eqref{eq:window} with $A_{k,R}(c)$ in place of $W$, simultaneously
for all $k,R$. This also holds within the family of single-output
closures defined in the lower-bound proof.
\end{theorem}

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Premise width $k$ & Rules per head $R$ & $\log(n+W)$ to within $O(\log(n+1))$\\
\midrule
Fixed & Unrestricted & $n/(k+1)$\\
Fixed & Two & $n$\\
Unrestricted & Two & $n/2$\\
Unrestricted & Unrestricted & $\log n$ exactly, since $W=0$\\
\bottomrule
\end{tabular}
\end{center}

The first row gives $n/3$ for binary rules. The two middle rows
show why a bound on alternative derivations also matters. The
proof separates the information in the list of rules from the
number of labels needed to address that information.

\subsection{Three ways to count a system}

The visible projections of the rule-closed sets of a conservative
system are exactly the $c$-closed sets. Indeed the projection of
any rule-closed set contains its visible closure, and any closed
visible set extends by saturation. Conversely, equality of the two
families gives~\eqref{eq:cons} by taking least supersets. This is
the connection to existentially quantified constraints. Counting
bounded-arity constraints with extra variables is an established
lower-bound method~\cite[Lemma~18 and Theorem~21]{LW}. We also
use two counts that exploit the cap on alternatives.

\begin{proof}[Proof of Theorem~\ref{thm:count}, lower bound]
Reserve one label $z$ as the only possible new visible conclusion.
Each subfamily of the middle layer of the remaining $n-1$ labels
specifies a closure by adding $z$ exactly when a member of the
subfamily is contained in the input. Distinct choices disagree
on a middle-layer input. Thus there are $2^M$ such closures, where
\[
       M=\binom{n-1}{\floor{(n-1)/2}}=\Theta(2^n/\sqrt n).
\]
Let $N=\floor{2^L/n^2}$. If $N<n$ the desired lower bound is
automatic. Otherwise, pad any system on at most $N$ labels to $N$
by unused names. The first $n$ names are visible. Three upper
bounds on the bits needed to specify the rules are
\begin{align*}
 &N\sum_{i=0}^{\min(k,N)}\binom Ni\le \mathrm e N^{k+1}
       &&\text{for finite $k$},\\
 &RNk\ceil{\log(N+1)}
       &&\text{for finite $k,R$},\\
 &RN(N+1)
       &&\text{for finite $R$}.
\end{align*}
The first records incidence of all possible rules, using
$\binom Ni\le N^i/i!$. The second lists up to $k$ names per body,
padded with zeros. To distinguish an unused slot from the empty
body, pad each head's list with the tautology $\{z'\}\to z'$ for
that head $z'$. Such rules never affect saturation. The third
uses a subset mask and a presence bit for each slot.

Use the count corresponding to a maximizing nonzero term
in~\eqref{eq:rate}. The resulting numbers of bits are bounded,
respectively, by
\[
  \mathrm e\,2^n/n^{2(k+1)},\qquad
  (n+1)2^n/n^2,\qquad 2\cdot 2^n/n^4 .
\]
Each is $o(M)$ uniformly. The counts also apply simultaneously.
In the first case the cap is ignored and only $k\le n$ need be
considered for $N\ge n$ and large $n$. In the second, both
parameters are at most $2^n$. In the third, only $R\le2^n$
matters. There are only $2^{O(n)}$ choices left. Their union accounts
for at most $2^{o(M)}$ closures. Outside this union $n+A_{k,R}(c)>N$
for every pair of parameters. Both families in the statement
have size at least $2^M$, giving the assertion.
\end{proof}

\subsection{Short bodies built from conjunctions}

\begin{proof}[Proof of the upper bound for $k\le 2n$]
Partition $E$ into $k+1$ blocks $E_1,\ldots,E_{k+1}$ of sizes at
most $\ceil{n/(k+1)}$, allowing empty blocks. In each block
make available a label $C_i(U)$ for the conjunction of every
subset $U\subseteq E_i$. Use an empty-body rule for truth, reuse
singletons and build larger conjunctions by appending one element.

For each $z\in E$ and $T\subseteq E_{k+1}$ introduce $Y_{z,T}$.
For each nonclosed $S$ choose just one $z(S)\in c(S)\setminus S$.
Include the first rule below for $z=z(S)$ and $T=S\cap E_{k+1}$,
and include the second once per pair $(z,T)$.
\[
 \{C_i(S\cap E_i):1\le i\le k\}\to Y_{z,T},
 \qquad \{Y_{z,T},C_{k+1}(T)\}\to z .
\]
For completeness, start at $S=I$. Each time $S$ is not closed,
the two displayed rules for its selected conclusion let us add
$z(S)$. Since
\[
           S\subsetneq S\cup\{z(S)\}\subseteq c(S),
\]
the closure is unchanged. In at most $n$ such visible additions
we reach $c(I)$. Intermediate conjunctions may take several rule
applications to derive.

Conversely put $F=c(I)$. Evaluate all conjunctions on $F$ and
each $Y_{z,T}$ as the disjunction of its producing bodies.
Whenever a second rule fires in this evaluation, some $S\subseteq F$
witnesses $z=z(S)\in c(S)\subseteq c(F)=F$. We have a rule-closed
extension of $F$, which bounds the saturation from above.

Before imposing the cap there are $O(n2^{n/(k+1)})$ new names
and at most $2^n$ rules of the first kind, one per nonclosed
input. The conjunction and second-stage rules number
$O(n2^{n/(k+1)})$. By~\eqref{eq:tree} the total auxiliary cost
is $O(n2^{n/(k+1)}+2^n/R)$, with $2^n/R=0$ for $R=\infty$.
For finite $R$, $2^n/R\le k2^L\le2n2^L$. This proves the upper
bound in~\eqref{eq:window}.
\end{proof}

\subsection{Wide bodies built from shared disjunctions}

\begin{proof}[Proof of the upper bound for $k>2n$]
If $R=\infty$, use the valid visible rules directly. Otherwise put
\[
 B=2^n/R,\qquad h=\min\{k/2,\max(1,\sqrt B)\},\qquad
 q=\floor{\log h}.
\]
Split $E=X\sqcup Y$ with $|Y|=q$. For every nonempty subset of
$Y$ make its disjunction available, by two unary rules combining
one element and the disjunction of the remaining elements.
Reuse singletons. This costs at most $2^q$ labels.

Fix $z\in E$ and $P\subseteq X$. Call $T\subseteq Y$ bad if
$z\notin c(P\cup T)$. If $Y$ is bad, omit the pair $(z,P)$.
Otherwise give $z$ one rule for $P$. Its body consists of the
members of $P$ together with the disjunction on $Y\setminus T$
for every bad $T$. Its width is at most $n+2^q\le k$.

For $D\subseteq Y$, all the disjunctions hold on $D$ exactly
when $z\in c(P\cup D)$. In fact failure of a disjunction means
$D\subseteq T$ for a bad $T$, and if $D$ is bad it supplies its
own failed test. This proves completeness by taking $P=I\cap X$
and $D=I\cap Y$ for the input $I$. For the upper inclusion evaluate
the disjunctions on $F=c(I)$. A satisfied body has $P\subseteq F$
and gives $z\in c(P\cup(F\cap Y))\subseteq F$.

There are at most $2^{n-q}$ rules per visible head. Including
the cap reduction, the cost is
\[
 O(2^q+n2^{n-q}/R)=O(h+nB/h)=O(n2^L).
\]
Indeed $h/2<2^q\le h$, $h\le\max(1,\sqrt B)\le2^L$, and
$B/h\le\max(1,\sqrt B,2B/k)\le 2\cdot2^L$. This completes
the proof of Theorem~\ref{thm:count}.
\end{proof}

For instance, if $\log k=\alpha n+O(\log(n+1))$ and
$\log R=\rho n+O(\log(n+1))$ with $\alpha>0$ and $\rho\ge0$,
the exponential rate is $\max\{0,1-\alpha-\rho,(1-\rho)/2\}$.
The disjunctions in the last construction explain why very long
premises can reduce the cost even when each head has few rules.

\subsection{Two boundaries of the estimate}

At small costs the logarithmic error can hide the difference
between zero and a positive number of auxiliaries. The exact
boundary follows from Sperner's theorem~\cite{Sperner}.

\begin{proposition}[When visible rules always suffice]\label{prop:zero}
For $n\ge1$,
\[
 W(n,k,R)=0
 \quad\Longleftrightarrow\quad
 k\ge n-1\quad\text{and}\quad R\ge
 \binom{n-1}{\floor{(n-1)/2}} .
\]
\end{proposition}
\begin{proof}
For each $z$ take all inclusion-minimal $B\subseteq E\setminus
\{z\}$ with $z\in c(B)$. The rules $B\to z$ suffice and their
bodies at each head form an antichain. In a uniform random ordering
of the other $n-1$ elements, at most one of these bodies can be
a prefix set. Each is a prefix set with probability
$1/\binom{n-1}{|B|}\ge 1/M$, with $M$ as in the lower-bound proof.
This gives the two upper bounds.

For necessity use closures with sole possible new conclusion $z$.
Without auxiliaries an input minimal for forcing $z$ must itself
be the body of a rule concluding $z$, since nothing else can be
added first. Requiring all other labels forces width $n-1$.
Requiring any middle-layer set forces $M$ distinct rules.
\end{proof}

At the other extreme, for fixed finite $k,R$ the single-output
family admits a sharper estimate by classical circuit synthesis.

\begin{corollary}\label{cor:oneout}
Fix finite $k,R\ge2$. On a fraction tending to one of the $2^M$
single-output closures in the lower-bound proof,
\[
                 A_{k,R}(c)=\Theta_{k,R}(2^n/n^{3/2}).
\]
\end{corollary}
\begin{proof}
The test for adding $z$ on the other $n-1$ bits is monotone. By the binary
monotone circuit upper bound of Red'kin, as recorded by
Korshunov~\cite[p.~950, (2.6)]{Korshunov}, it can be computed
using $O(M/n)$ AND and OR gates. Give each gate a label.
An AND uses one binary rule and an OR uses two unary rules.
Constants require at most an empty-body rule, and the final
gate implies $z$. Conversely put $N=\floor{M/(4Rkn)}$.
For large $n$, the second encoding in the lower-bound proof
uses at most $M/2$ bits on $N$ labels, even with feedback.
Only a vanishing fraction of the $2^M$ closures can fit, and
$N$ grows faster than $n$.
\end{proof}

An exponent of $1/2$ also occurs for ordinary unbounded fan-in
circuits with negated inputs~\cite{Sergeev}. Here all rules are
positive and a body carries no separate label cost. The content
of~\eqref{eq:rate} is the joint dependence on both rule bounds
under this cost convention.

\section{An exact cost for two kinds of equality}\label{sec:fan}

The preceding lower bound counts possible systems. In a single
instance a proof of one missing label can already witness the
entire cost.

Let $f:X\to Y$ be a map of nonempty sets. On $X^n$, $n\ge4$,
take one test $f(x_i)=f(x_j)$ for each boundary edge $ij$ of the
polygon $1,2,\ldots,n,1$. For each diagonal $1j$ with
$3\le j\le n-1$ take the stronger test $x_1=x_j$. Call these
the image tests and the exact tests, respectively. Let $c_f$
be their closure.

\begin{theorem}[Mixed equality fan]\label{thm:fan}
For finite $k\ge2$, with no cap on the number of rules per head,
\[
 A_k(c_f)=
 \begin{cases}
 0 &\text{if $f$ is constant or injective},\\
 \ceil{(n-2)/(k-1)}-1 &\text{otherwise}.
 \end{cases}
\]
The upper bound uses only additional image tests. The lower bound
allows arbitrary auxiliary labels.
\end{theorem}

\begin{proof}
If $f$ is constant, the boundary tests are unconditional. For
$|X|>1$ no omitted exact test is forced, since its noncentral
endpoint is free. For $|X|=1$ all tests are unconditional.

Suppose $f$ is neither constant nor injective. No unasserted exact
test is forced. Assign all vertices a common value except the
noncentral endpoint of the test, and assign that endpoint a
different value in the same fibre. An image test follows exactly
when its endpoints are connected by asserted edges of either
kind. To separate disconnected endpoints, assign constant values
to components using two distinct images.

Take as input the boundary path $1,2,\ldots,n$. Its only new
visible consequence is the closing edge, and deletion of any
input destroys that consequence. Trace a derivation of the closing
edge back through the rule that first produced each used label.
All $n-1$ inputs occur, since the retained rules would otherwise
work on a proper subset. If there are $v$ derived vertices, the
underlying graph is connected, so the number of arcs satisfies
\[
                n-2+v\ \le\ \#\text{arcs}\ \le\ kv .
\]
Only the last of the $v$ vertices is visible. Thus $v-1$ distinct
auxiliaries are necessary, even if intermediate deductions are
shared.

For the matching construction choose
$2=i_0<i_1<\cdots<i_s=n$ with gaps at most $k-1$ and
$s=\ceil{(n-2)/(k-1)}$. Introduce an image test on each of the
$s-1$ interior spokes $1i_j$. Include all rules that derive an
available image test from a path of at most $k$ tests of either
kind between its endpoints. In particular a supplied exact test
can give the image test on the same edge.

To see completeness, consider the simple graph of boundary edges,
chosen spokes and just the exact diagonals supplied in the input.
Every cycle passes through vertex $1$ and otherwise follows the
chain $2,\ldots,n$. A chordless cycle therefore has length at
most $k+1$. Consider a target image edge and a simple path of
supplied or already derived tests joining its endpoints. We
induct on path length. Up to length $k$ the path rule applies.
Otherwise close the path by the target and split the cycle
along a chord. The chord is either supplied or has an image
test that follows by induction on the side away from the target.
The shorter path on the other side now uses an available chord,
so induction yields the target. No exact conclusion needs to be
added.

Finally, if $f$ is injective all tests are ordinary equalities.
The same argument with all spokes available as targets has only
triangles as chordless cycles. Binary rules suffice without
auxiliaries.
\end{proof}

Chordal completion is a standard tool for transitivity constraints
\cite{BV}. Here an exact diagonal can help when supplied but cannot
generally be inferred from an image path. That asymmetry accounts
for the gap between the two cases of the theorem.

\begin{example}
For $f(x)=x^3$ on $\F_{2^m}$, the multiplicative group is cyclic
of order $2^m-1$. The cube map is injective exactly when $m$ is
odd, and it is never constant. At width two the cost is zero for
odd $m$ and $n-3$ for even $m$.
\end{example}

\begin{corollary}\label{cor:locus}
Fix $n\ge4$. Let $V(K)\subseteq K^d$ be specified over varying fields $K$
by a fixed Boolean combination of integer polynomial equations.
There is a family of tests given by constructible conditions whose
binary cost equals $n-3$ when $V(K)$ is nonempty and zero otherwise.
\end{corollary}
\begin{proof}
Take the disjoint union of $V(K)$ and two distinguished points
$u,v$. Map $V(K)$ and $u$ to $0$, and $v$ to $1$. The map is
nonconstant and fails to be injective precisely when $V(K)$ is
nonempty. Disjoint tags can be encoded by two bits, so the tests
of Theorem~\ref{thm:fan} are constructible over every field.
\end{proof}

\section{What an intermediate label must certify}\label{sec:cert}

For the fan, a single derivation was enough. A semantic restriction
can force many derivations to use \emph{different} auxiliary
labels. We measure this by the fraction of inputs on which the
same label can serve as an intermediate assertion.

In a sound interpretation write $T\models z$ when $X(T)\subseteq
X_z$, for $T\subseteq E$ and $z\in E\cup Q$. Put
\[
 \lambda_z(S)=\min\{|T|:T\subseteq S,\ T\models z\},
 \qquad \min\varnothing=\infty.
\]
This is the size of a smallest semantic certificate inside $S$.
It can be small even when $z$ has no derivation from $S$. The use of a subadditive support measure to find
an intermediate proof line has a precedent in proof complexity
\cite[Section~5]{BW}.

\begin{theorem}[Cover by intermediate certificates]\label{thm:cover}
Let $k$ be finite and $t\ge1$ an integer. Let $\pi$ be a
distribution on visible inputs $S$ such that $\lambda_e(S)>kt$
for all $e\in E\setminus S$ on its support. Suppose sound rules
of width at most $k$ derive at least one new visible label with
probability $\eta$. Then
\begin{equation}\label{eq:cover}
      \eta\le\sum_{z\in Q}\Pr_{S\sim\pi}\{t<\lambda_z(S)\le kt\}.
\end{equation}
The inequality also holds if success requires a specified new
visible output depending on the input.
\end{theorem}
\begin{proof}
On a successful input stop at the first step producing a label
$z$ with $\lambda_z(S)>t$. Such a step is necessary, since every
input label has a certificate of size at most one and the new visible
output has no certificate of size at most $kt$ inside $S$.
Unite certificates of size
at most $t$ for the premises of the stopping step. Soundness
gives $\lambda_z(S)\le kt$, including for an empty union. Thus
$z$ must be auxiliary. Taking a union bound proves the claim.
\end{proof}

\subsection{Extensions of a matroid}

Let $M$ be a matroid of rank $r<n$ on $E$, $|E|=n$, and let
$g$ be its girth, the minimum size of a circuit. Require the
auxiliaries to be elements of a single matroid $N$ on $E\cup Q$
whose restriction to $E$ is $M$. A rule is sound when its head
lies in the closure of its body in $N$. This fits the semantic
model by taking the flats of $N$ as objects and membership as
the tests. Intersection of the flats containing a set gives its
closure. We require no representation over a field. For matroid
terminology see~\cite{Oxley}, and for the relation with Horn
functions see~\cite{BBM}.

Write $T(n,r,s)$ for the Tur\'an number, the minimum size of
a family of $s$-subsets of $E$ such that each $r$-subset contains
a member of the family~\cite{Sidorenko}. This is a covering
condition on all $r$-subsets, including those that do not span.

\begin{theorem}[Partial and complete recovery]\label{thm:matroid}
Suppose $2kt<g$, with $k,t$ as in Theorem~\ref{thm:cover}. Put
$s=t+1$ and $A=|Q|$. For sound rules of width at most $k$, let
$\eta$ be the probability of deriving some element of
$E\setminus S$ from a uniform $r$-subset $S$ of $E$. Then
\begin{equation}\label{eq:partial}
 A\ \ge\ \eta\frac{\binom ns}{\binom rs}
       \ \ge\ \eta(n/r)^s .
\end{equation}
If the rules recover $\cl_M(S)$ on every visible input $S$, then
\begin{equation}\label{eq:full}
 A\ \ge\ T(n,r,s)\ \ge\ b_s(n),\qquad
 b_s(r)=1,\quad b_s(q)=\ceil{\frac{q\,b_s(q-1)}{q-s}}\quad(r<q\le n).
\end{equation}
For several positive integers $t_i$ with $2kt_i<g$ and disjoint
intervals $(t_i,kt_i]$, one can add the bounds over $i$. In
particular, complete recovery requires at least
$\sum_i T(n,r,t_i+1)$ auxiliary elements.
\end{theorem}

\begin{proof}
A missing visible element in the closure of an input requires at
least $g-1$ visible elements, by the circuit characterization of
closure. In particular the hypothesis of Theorem~\ref{thm:cover}
holds. Also $2kt<g\le r+1$ implies $s\le r$.

For each $z\in Q$ there is at most one inclusion-minimal visible
support of size at most $kt$, where a support is a visible set
spanning $z$ in $N$. Indeed the union of two such supports has
size below $g$ and is independent in $M$, hence in $N$. Adjoining
$z$ gives a unique circuit, so the two minimal supports coincide.
For a loop the unique minimal support is empty.

Whenever $t<\lambda_z(S)\le kt$, the input thus contains a fixed
minimal support $T_z$ of size between $s$ and $kt$. For every
such $z$ mark one $s$-subset $D_z$ of $T_z$, once for all inputs.
The probability that $D_z\subseteq S$ is $\binom rs/\binom ns$.
Apply~\eqref{eq:cover} and use $(n-i)/(r-i)\ge n/r$ for
$0\le i<s$ to obtain~\eqref{eq:partial}.

Now assume complete recovery. Every $r$-subset $S$ contains a
mark. To see this even when $S$ does not span, pick $x\in E\setminus S$
and a circuit $C\subseteq S\cup\{x\}$. If $x\in C$, put $e=x$.
Otherwise choose any $e\in C$. In both cases $C\setminus\{e\}$
is contained in $S$. Recovery of $e$ from this input
requires an intermediate certificate, hence a mark inside $S$.
Consequently the distinct marks form a Tur\'an system.

For completeness, the standard recursive bound for this covering
problem follows by deleting one point at a time. Every $q$-subset
contains at least $b_s(q)$ distinct marks by induction. The case
$q=r$ was just proved. Each of the $q$ subsets of size $q-1$
contains at least $b_s(q-1)$ marks, and a mark inside the original
set is counted $q-s$ times. Rounding up gives~\eqref{eq:full}.
Finally each bound uses only labels whose unique short minimal
support has size in $(t,kt]$. Uniqueness at the largest scale
makes these classes of labels disjoint for disjoint intervals.
This proves additivity of the lower bounds.
\end{proof}

The first step of the recursion requires at least two marks in
each $(r+1)$-set. Double counting those marks alone gives
$2\binom ns/\binom{r+1}s$. Retaining the integer rounding at
each step can improve this estimate.

\subsection{The price of requiring extension elements}

A simple matroid is line-closed if every set containing the line
through each pair of its points is a flat~\cite{Halsey,Falk}.
Thus closing under all binary line rules computes the matroid
closure. Supersolvable geometries are line-closed~\cite{Halsey}.
Wanner and Ziegler~\cite{WZ} proved existence of finite
supersolvable extensions. Kabat~\cite{Kabat} studies the number of
lines one must add to obtain supersolvable line arrangements in
the complex projective plane.

\begin{corollary}\label{cor:uniform}
Every finite simple line-closed extension of the uniform matroid
$U_{r,2r}$, in particular every finite simple supersolvable
extension, adds at least $2^{\floor{r/4}+1}$ elements for $r\ge4$.
\end{corollary}
\begin{proof}
Every $r$-subset spans all visible elements, so $\eta=1$ for the
line rules. Take $k=2$ and $t=\floor{r/4}$. Then $2kt\le r<g=r+1$.
Apply~\eqref{eq:partial}.
\end{proof}

With unrestricted meanings the same visible problem has a
quadratic-size binary construction. Let $C_{i,j}$ record that at
least $j$ of the first $i$ visible tests hold, for $0\le i\le
2r$ and $0\le j\le r$. Supply $C_{i,0}$ unconditionally, leave
$C_{0,j}$ unproduced for $j>0$, and use
\[
 C_{i-1,j}\to C_{i,j},\qquad
 \{C_{i-1,j-1},i\}\to C_{i,j}\qquad (i,j\ge1).
\]
From $C_{2r,r}$ conclude every visible element. Before any new
visible conclusion, these rules compute the thresholds on the
input. Thus no input of size below $r$ grows and every input
of size at least $r$ recovers all elements. Proposition
\ref{prop:monotone} supplies sound meanings. The exponential
lower bound is a consequence of requiring the auxiliary labels
to be elements of one matroid extension.

For a numerical comparison let $r=80$ and $n=160$. The threshold
construction uses at most $161\cdot81=13\,041$ auxiliaries.
For complete binary recovery with extension elements take
$t_i=20,10,5,2,1$. The five intervals are disjoint and
$4t_i<81$. The recursion in~\eqref{eq:full} gives the lower bound
\[
 26\,161\,545+14\,472+631+136+83=26\,176\,867 .
\]
Both bounds concern the same visible closure. Only the permitted
meanings of the auxiliary labels differ.

\section{Can a prescribed rule system be interpreted?}\label{sec:fixed}

We now fix the rules. The objects are the points of $K^d$ for a
field $K$. Each visible label $e$ tests $\ell_e(x)=0$ for a
linear form $\ell_e$. We allow zero and repeated forms. Each
auxiliary must be the common zero set of finitely many polynomials
over $K$ of total degree at most $D$, where $D\ge1$. There is
no bound on the number of equations per name. Constants are
allowed, so both the empty set and the whole space are available.

For $H=\binom{d+D}D$, let $\nu_D(x)\in K^H$ list the monomials
of total degree at most $D$ evaluated at $x$, including $1$.
Define
\[
 \cD(Y)=\{x\in K^d:\nu_D(x)\in\spn_K\{\nu_D(y):y\in Y\}\}.
\]
This is the degree closure used in the polynomial method
\cite{NW}. It is the smallest allowed set containing $Y$.
Indeed the annihilator of the displayed span gives precisely
the coefficients of all allowed equations true on $Y$. A basis
suffices. This argument does not assume that the monomials are
independent as functions on $K^d$. The constant coordinate gives
$\cD(\varnothing)=\varnothing$.

Least models and approximation by restricted classes of predicates
are familiar in Horn verification~\cite{KG}. Linear algebra in
spaces of monomials is also used to compute program invariants
\cite{MOS}. Here the bound on the degree gives a finite height
for an exact feasibility test within the specified language.

\begin{theorem}[Least truth sets]\label{thm:least}
Let the skeleton have $a$ auxiliary labels. Keep visible truth
sets fixed and initialize $X_z^0=\varnothing$ for $z\in Q$.
Update all auxiliary sets simultaneously by
\begin{equation}\label{eq:iteration}
 X_z^{j+1}=\cD\left(X_z^j\ \cup\
            \bigcup_{B\to z}\ \bigcap_{w\in B} X_w^j\right).
\end{equation}
An empty intersection is $K^d$. After at most $aH$ strict rounds
the sets stabilize at the componentwise least allowed solution
of the auxiliary-headed rules. The skeleton is feasible if and
only if all visible-headed rules hold there.
\end{theorem}
\begin{proof}
The updates are increasing. Since the old sets are degree-closed,
strict growth of any set strictly increases the dimension of its
monomial span. The sum of these dimensions is at most $aH$.
At stabilization every auxiliary-headed rule holds. Every
solution of these rules contains the initial tuple and hence
each iterate by monotonicity. If a visible-headed rule fails
at the least tuple, the same point violates it at every larger
tuple, since its conclusion is fixed. Otherwise the least tuple
is itself a solution of all rules.
\end{proof}

For~\eqref{eq:opening} the forced union of the axes has degree-one
closure equal to the entire plane. Its degree-two closure is
the union itself. The theorem thus recovers the two outcomes
without guessing a formula for $Z$.

\begin{proposition}[Finite obstruction]\label{prop:obstruction}
For fixed integer visible forms, a fixed skeleton and fixed $D$,
infeasibility is expressed by an existential sentence of rings
over $\ZZ$, valid as a criterion in every field. In particular,
infeasibility persists under field extension.
\end{proposition}
\begin{proof}
For each auxiliary $z$ maintain a list of points, initially empty.
Its current set consists of the points whose monomial vectors
lie in the span of the listed vectors. A permitted step appends
one point to the list of $z$ if it satisfies a body producing
$z$ in the current sets. One may stop with a witness to the
failure of a visible-headed rule.

Every list so obtained stays inside the corresponding set of any
allowed solution of the auxiliary-headed rules. Thus a witnessed
failure certifies infeasibility. Conversely, while such an
auxiliary rule fails, append a violating point. Each such step
increases a span dimension. Within $aH$ steps the auxiliary
rules hold, and if the skeleton is infeasible some visible rule
must now fail.

For a list $u_1,\ldots,u_m$, membership of $x$ requires only
scalars satisfying $\nu_D(x)=\sum_{i=1}^m b_i\nu_D(u_i)$.
The empty list gives the impossible equality $\nu_D(x)=0$.
Disjoin over all sequences of at most $aH$ rule choices and all
final visible rules. No strict growth need be asserted in this
formula. The final inequation $\ell_e(x)\ne0$ can be written
$y\ell_e(x)=1$ with a new witness $y$. This gives the promised
sentence, and all its witnesses survive extension of the field.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Degree one reduces to a rank calculation}

\begin{proposition}\label{prop:dual}
Put $U_e=K\ell_e$ for $e\in E$ and initialize
$U_z=(K^d)^*$ for $z\in Q$. Perform simultaneous updates
\begin{equation}\label{eq:dual}
      U_z\ \longleftarrow\ U_z\cap
                \bigcap_{B\to z}\left(\sum_{w\in B}U_w\right)
\end{equation}
with empty sum zero and empty intersection the whole dual.
There are at most $ad$ strict rounds. Degree-one feasibility is
equivalent to $\ell_e\in\sum_{w\in B}U_w$ for every $B\to e$
with visible head, at stabilization.
\end{proposition}
\begin{proof}
For $D=1$ the closure in~\eqref{eq:iteration} is affine hull.
Each iterate is empty or a linear subspace, since a nonempty
union of linear subspaces has affine hull equal to its linear
span. If the least tuple is feasible, replace all its empty
entries simultaneously by $\{0\}$. If a premise previously had empty truth set,
the new premise intersection is contained in $\{0\}$,
and every head contains zero. All other rules stay sound.
Thus a homogeneous solution exists whenever an affine one does.

Start instead from $\{0\}$ and take linear spans in the update.
This gives the least homogeneous solution of the auxiliary rules
by the same induction. Taking annihilators gives~\eqref{eq:dual},
using that the annihilator of an intersection is the sum of the
annihilators. Dimensions now decrease and the final containment
tests are precisely soundness of the visible rules.
\end{proof}

\subsection{An extension can destroy a quadratic interpretation}

\begin{example}\label{ex:quad}
Over a field of odd characteristic use coordinates $x,y,z,t$.
Take as visible tests the vanishing of
\[
                x,\ y,\ z,\ t,\ x-t,\ y-z,\ x-y,\ z+t .
\]
Include all valid visible rules, without width or head caps.
Add one auxiliary $Z$ and the four rules
\begin{align*}
 (x=0,\ z=0)&\to Z, & (y=0,\ t=0)&\to Z,\\
 (x=t,\ y=z)&\to Z, & (Z,\ x=y,\ z=-t)&\to (t=0).
\end{align*}
The least degree-two meaning of the first three rules is the
quadric $xy-zt=0$. Indeed the first two planes leave only the
monomials $xy,xt,zy,zt$ in any vanishing polynomial of degree at
most two. Substitution of $x=t,\ y=z$ leaves only multiples of
$xy-zt$. Coefficient comparison is valid since the field has
more than two elements and each variable has degree at most two.

The final body on the quadric requires $x^2+t^2=0$. Thus degree
two works exactly when $-1$ is not a square. It works over $\F_3$
and fails over $\F_9$. In degree three the union of the three
planes itself is allowed. Take all products obtained by choosing
one defining form from each plane. A point outside the union
makes at least one such product nonzero. On each plane the final
rule holds, using $2t=0$ on the third plane under the other
premises. Hence the skeleton is conservative in both fields.
If the rules may be redesigned, the visible rules alone suffice.
\end{example}

\subsection{One test for all conservative systems}\label{sec:threshold}

The minimum degree can vary from one skeleton to another. We now ask for
the least positive degree $D_*(K)$ that works for \emph{every}
conservative skeleton on the given visible forms, with no bound on
the number of labels or rules. This is a question about preserving
the rules exactly.

Let $\mathcal H$ be the set of hyperplanes of the visible matroid.
These are the maximal proper flats in $E$, distinct from the
geometric hyperplanes $\ker\ell_e$ in $K^d$. The complement of a
matroid hyperplane is a cocircuit. For $F\in\mathcal H$ put
\[
   Y_F=\bigcup_{e\notin F}\ker\ell_e,\qquad B_F=\cD(Y_F).
\]
Every flat is the intersection of the matroid hyperplanes
containing it. Indeed, for any element outside the flat, extend a
basis of the flat together with that element to a basis of $E$.
Removing the element and taking closure gives a separating
hyperplane. Here and below the intersection of no subsets of $E$
is $E$.

\Needspace{13\baselineskip}
\begin{theorem}[Universal degree test]\label{thm:universal}
For a fixed list of visible linear forms and $D\ge1$, the following
are equivalent.
\begin{enumerate}
\item Every conservative skeleton admits an interpretation in degree $D$.
\item The skeleton with one label $Z_F$ per $F\in\mathcal H$ and rules
\begin{equation}\label{eq:test}
     e\to Z_F \quad(e\notin F),\qquad
     \{Z_F:F\in\mathcal H,\ e\notin F\}\to e\quad(e\in E)
\end{equation}
admits such an interpretation.
\item At every point $x$ the visible profile satisfies
\begin{equation}\label{eq:profile}
          P(x)=\{e:\ell_e(x)=0\}
             =\bigcap_{\substack{F\in\mathcal H\\ x\notin B_F}} F .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
The skeleton~\eqref{eq:test} is conservative. From an input $S$
the first rules give $Z_F$ whenever $S\not\subseteq F$.
The second rules then give exactly the intersection of the
hyperplanes containing $S$, which is its closure. Replacing $S$
by that closure changes none of the tests $S\subseteq F$.
This proves the first implication.

The least allowed set for $Z_F$ under the first rules is $B_F$.
If $x\notin B_F$ then $P(x)\subseteq F$. Soundness of the second
rules at these least sets says precisely that each $e\notin P(x)$
is excluded by some $F$ with $x\notin B_F$. By
Theorem~\ref{thm:least} this gives the equivalence of the last
two conditions.

Assume~\eqref{eq:profile} and take any conservative $\Pi$.
For each of its auxiliary labels $z$ assign the allowed set
\[
           X_z=\bigcap_{\substack{F\in\mathcal H\\
                               z\notin\SatR(F)}} B_F ,
\]
where an empty intersection means $K^d$. The true labels at a point
$x$ are then exactly
$\bigcap_{F:\,x\notin B_F}\SatR(F)$. For auxiliary labels this is
the definition, and for visible labels it follows from
$\SatR(F)\cap E=F$ and~\eqref{eq:profile}. Intersections of
rule-closed sets are rule-closed, including the full label set
for an empty intersection. This proves soundness of every rule.
\end{proof}

\begin{corollary}[Degree thresholds]\label{cor:delta}
For positive visible rank put
\[
 h=\max_{F\in\mathcal H}\operatorname{rank}\{\ell_e:e\notin F\},
 \qquad
 \Delta=\max_{F\in\mathcal H}|\{\ker\ell_e:e\notin F\}|.
\]
Thus $h$ is the maximum rank of a cocircuit, and $\Delta$ is the
maximum size of a cocircuit after removing loops and keeping
one representative per parallel class. Then
\[
 h\le D_*(K)\le\Delta\le n,\qquad
 D_*(\F_2)=h\ \text{for binary lists},\qquad
 D_*(K)=\Delta\ \text{if }|K|\ge\Delta .
\]
For rank zero $D_*(K)=1$.
\end{corollary}
\begin{proof}
For each $F$ the product of one defining form per distinct kernel
outside $F$ defines $Y_F$ by one equation. Products over
cocircuits also occur in zonotopal algebra~\cite{Lenz}.
If $D\ge\Delta$, then $B_F=Y_F$ and $x\notin Y_F$ exactly
when $P(x)\subseteq F$. Since each profile is a flat,
\eqref{eq:profile} follows.

Fix any $F$. Choose $x\in X(F)\setminus X(E)$, possible because
$F$ has rank one less than $E$. Then $P(x)=F$ by maximality,
and only $F$ among the hyperplanes contains this profile. Thus
\eqref{eq:profile} requires $x\notin B_F$. Some polynomial of
degree at most $D$ must vanish on $Y_F$ and be nonzero at $x$.

Take a basis $u_1,\ldots,u_m$ of the span of the outside forms
from among those forms. Use them as the first $m$ linear coordinates.
Fix the other coordinates at their values at $x$ and vary each
$u_i$ between $0$ and $u_i(x)\ne0$. All grid points except $x$
belong to $Y_F$. A separating polynomial must have degree at least
$m$. Indeed its alternating sum over this grid is nonzero,
whereas each monomial of degree below $m$ omits some varying
coordinate and cancels in pairs. This is a special case of a
finite-grid degree bound~\cite{Grid}. Maximizing gives $D_*(K)\ge h$.

Over $\F_2$ every outside form takes value $1$ at $x$. A point
where $u_1,\ldots,u_m$ all equal $1$ agrees with $x$ on every
outside form, since these forms are linear combinations of the
$u_i$. Hence $u_1\cdots u_m=0$ defines $Y_F$, proving the binary
upper bound.

Finally choose $F$ attaining $\Delta$. If $D<\Delta\le |K|$,
a polynomial of degree at most $D$ vanishing on $Y_F$ restricts
to the zero polynomial on each constituent kernel. In coordinates
on that kernel this follows by univariate interpolation in each
variable. Every defining linear form therefore divides the
polynomial. Taking one per distinct kernel gives pairwise
nonproportional factors, so their product divides it. The degree
bound forces the polynomial to be zero, contrary to separation.
At rank zero all visible tests are true and one may make every
auxiliary true.
\end{proof}

\begin{example}[The same seven forms over two fields]\label{ex:fano}
Take all seven nonzero binary linear forms in three variables.
Each matroid hyperplane consists of three forms. Its complement
has four distinct directions and spans rank three, since a
binary plane contains only three nonzero vectors. Thus $h=3$
and $\Delta=4$. Passing from $\F_2$ to $\F_4$ preserves all
visible ranks, yet Corollary~\ref{cor:delta} gives
\[
                 D_*(\F_2)=3,\qquad D_*(\F_4)=4 .
\]
This jump concerns interpretation of every prescribed system.
It does not assert a jump in a minimum over redesigned rules.
\end{example}

\section{Which budgets survive a change of field?}\label{sec:transfer}

Fix the list of visible forms and $D$. Write $\Reg_D(K;k,R)$
for the set of all triples $(a,b,m)\in\N^3$ for which some
complete semantic presentation over $K$ uses at most $a$ auxiliary
labels, $b$ distinct bodies and $m$ rules, subject to bounds
$k,R$. A body is counted once across all heads. A triple specifies
three simultaneous upper bounds, so this region records tradeoffs
that would be lost by minimizing one cost at a time.

\subsection{One finite list for all budgets}

\begin{lemma}\label{lem:finite}
For each visible length $n$ there is a finite list of skeletons
sufficient to test membership in all these regions, simultaneously
for all fields, lists of $n$ linear forms, degrees $D\ge1$, bounds
$k,R$ and triples $(a,b,m)$.
\end{lemma}
\begin{proof}
Apply Section~\ref{sec:setup} with $k=R=2$ to all closures on
$[n]$. The conjunctions and copies have linear definitions.
Take a common coordinatewise bound $(a_0,b_0,m_0)$ for these
finitely many constructions. They cover every budget dominating
this triple.

Otherwise at least one budget coordinate is bounded by the
corresponding fixed threshold. A bound on the number of names
already suffices. Under a rule bound, delete auxiliaries that
have no producing rule, discarding every rule using any such
premise. Repeat until each remaining auxiliary has a producer.
This preserves visible saturation, since an unproduced label
never appears. It leaves at most $m$ auxiliary names.

Under a body bound perform the same deletion. Group the remaining
auxiliaries by their sets of producing bodies. There are at most
$2^b-1$ nonempty possibilities. Merge each class into one name
and give it the intersection of the original truth sets, still
defined by equations of degree at most $D$. In every rule replace
names by their class names and remove repetitions. Every body
producing one member of a class produced them all. Shrinking its
premise sets semantically therefore gives a sound rule for the
intersection. Rules with visible heads remain sound as well.

All members of a class appear together in simultaneous forward
chaining, starting with none. Inductively a translated body is
present exactly when its original body is present. This preserves
visible deductions, even in cycles. Each body has just one image,
and the producers at a merged head are images of one common set.
Thus the bounds $k,R$ still hold and no cost increases.

We may consequently restrict to at most
$\max\{a_0,m_0,2^{b_0}-1\}$ auxiliary names. With fixed names
there are finitely many rules and hence finitely many skeletons.
\end{proof}

\subsection{Scalar extension and reduction}

\begin{theorem}\label{thm:extension}
For $K\subseteq F$ and the same forms extended to $F$,
\[
 \Reg_D(F;k,R)\subseteq\Reg_D(K;k,R),\qquad
 \Reg_1(F;k,R)=\Reg_1(K;k,R).
\]
For a fixed rational list there are only finitely many exceptional
primes outside which the degree-one region over $\QQ$ agrees with
that over every extension of $\F_p$ after reduction, for all
$k,R$ at once.
\end{theorem}
\begin{proof}
The visible closure is given by membership of $\ell_e$ in the
span of the input forms. It is unchanged by scalar extension,
so conservativity is unchanged. For the inclusion, apply the witness argument of
Proposition~\ref{prop:obstruction} with the coefficients of the
forms as parameters in $K$. Infeasibility over $K$ persists over
$F$ because every witness still works there. In degree one,
sums, intersections and containments in~\eqref{eq:dual} commute with scalar extension,
giving equality by Proposition~\ref{prop:dual}.

Over $\QQ$ take the finite list in Lemma~\ref{lem:finite}. In
the visible rank tests and all the dual calculations, exclude
primes dividing denominators or numerators of nonzero pivots
and nonzero entries used in decisions. This finite exclusion
preserves the same calculations and answers after reduction.
Degree-one extension invariance gives the rest.
\end{proof}

\Needspace{10\baselineskip}
\begin{theorem}[Simultaneous stabilization]\label{thm:arithmetic}
Fix the integer visible forms. There is a positive integer $M$
such that for every prime $p$, every positive multiple $j$ of $M$,
all degrees $D\ge1$ and all $k,R$,
\[
 \Reg_D(\F_{p^j};k,R)=\Reg_D(\overline{\F}_p;k,R).
\]
Outside a single finite set of primes, these regions also equal
$\Reg_D(\overline{\QQ};k,R)$.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:delta}, once $D\ge\max\{1,n\}$ every
conservative skeleton is feasible, so all larger degrees give the
same region. It suffices to treat the finite list from
Lemma~\ref{lem:finite} at degrees $1$ through $\max\{1,n\}$
simultaneously. Away from the prime divisors of
nonzero visible minors the visible matroid agrees with that in
characteristic zero. In each characteristic the visible matroid
is constant under extension.

By Proposition~\ref{prop:obstruction}, each obstruction is a
finite disjunction of systems of polynomial equations over $\ZZ$.
If a system has no point over $\overline{\QQ}$, the weak
Nullstellensatz gives a polynomial combination of its equations
equal to $1$ over $\overline{\QQ}$. At the degrees of this
combination the coefficients solve a finite linear system over
$\QQ$, so rational coefficients suffice. Clear denominators
to obtain a nonzero integer in the ideal. Only primes dividing
that integer can give solutions.

For each obstruction true over $\overline{\QQ}$ choose one
witness over a number field $L$. Outside finitely many primes
its coordinates are integral at every prime of $L$ above $p$.
Reduction at any such prime gives a witness in a residue field
$\F_{p^f}$ with $f\le[L:\QQ]$. A common multiple of all the
possible residue degrees works for this finite collection.
Thus, away from finitely many primes, the truth values over
$\overline{\QQ}$, over $\overline{\F}_p$ and over all the
indicated finite fields coincide.

For each excluded prime, each obstruction true in
$\overline{\F}_p$ has finitely many witness coordinates, hence
a witness over some finite subfield. Enlarge the common multiple
to include these finitely many degrees. Obstructions false in
the algebraic closure remain false in every subfield. This proves
the first assertion at the excluded primes as well. Testing
conservativity and the three costs on the finite list now gives
both claims.
\end{proof}

The divisibility condition on $j$ matters for the witness
argument. In Example~\ref{ex:quad} the quadratic obstruction
over $\F_{3^j}$ occurs precisely for even $j$. That example
concerns one skeleton. A change in the optimized region would
require excluding every competing skeleton within a budget.
Lemma~\ref{lem:finite} makes this distinction explicit. It gives
a finite reduction, without any efficiency claim or assumption
of a general decision procedure for existential questions over
the base field.

\Needspace{16\baselineskip}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}